\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Extremal coefficients and a hook inequality for type-B Narayana Hankel immanants},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\Imm}{Imm}

\title{Extremal coefficients and a hook inequality for type-B Narayana Hankel immanants}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Coefficientwise total nonnegativity of a polynomial Hankel matrix raises
the question of which immanant inequalities also hold coefficientwise.
We study ordered submatrices of the Hankel matrix of type-\(B\) Narayana
polynomials. For every irreducible shape \(\lambda\) of size \(k\), we
determine the least and greatest exponents of the immanant as
\(n(\lambda)\) and \(D-n(\lambda)\), where
\(n(\lambda)=\sum_r(r-1)\lambda_r\) and \(D\) is the sum of the row and
column indices. We express their common coefficient by coefficient
extraction and bound it below by
\(2^{k-\lambda_1}\prod_r\lambda_r!\).
In every order \(k\ge2\), the \((2,1^{k-2})\) immanant
coefficientwise dominates \(k-1\) times the determinant.
Every irreducible immanant through order four is coefficientwise
nonnegative, as are the determinant and permanent in every order.
The endpoint proof combines Young's rule with a Pascal path model.
The hook inequality follows from an aligned minor deletion inequality
that is preserved under matrix multiplication.
\end{abstract}

\vspace{4pt}
{\small
\noindent\textbf{Keywords:} Immanant, Hankel matrix, Total nonnegativity, Narayana polynomial, Production matrix\\[2pt]
\noindent\textbf{MSC 2020:} 15A15, 15B48, 05A19
}

\section{Introduction}

A real totally nonnegative matrix has nonnegative irreducible
immanants by Stembridge's theorem \cite{Stembridge1991}.
Skandera's chain of inequalities for normalized hook immanants
also places each of them above the determinant \cite{Skandera2026}.
For a matrix with polynomial entries, one can ask whether analogous
inequalities hold in the coefficientwise order. This distinction is
relevant for polynomial moment sequences, whose Hankel minors often
have nonnegative coefficients.

Let \(W_n(q)=\sum_{u=0}^n\binom{n}{u}^2q^u\) be the type-\(B\)
Narayana polynomial, and set \(H=(W_{i+j}(q))_{i,j\ge0}\).
All row and column lists are strictly increasing. For lists
\(I=(i_1,\ldots,i_k)\) and \(J=(j_1,\ldots,j_k)\) of nonnegative
indices, put \(M=H[I,J]\). For \(\lambda\vdash k\), write
\(\chi^\lambda\) for the corresponding irreducible character of
the symmetric group \(S_k\) and put
\begin{equation}\label{eq:immanant}
 F_\lambda(q)=\Imm_\lambda(M)
 =\sum_{\sigma\in S_k}\chi^\lambda(\sigma)
    \prod_{a=1}^k M_{a,\sigma(a)}.
\end{equation}
The same formula defines \(\Imm_\lambda\) on any square matrix of order \(k\).
Write \(f\succeq g\) when \(f-g\in\mathbb Z_{\ge0}[q]\).
Wang and Zhu proved coefficientwise nonnegativity of all ordered
minors of \(H\) \cite[Corollary~3.4(vi)]{WangZhu}.
Li et al.\ gave a signed planar-network proof of that determinant
theorem. Their Conjecture~5.1 asserts that \(F_\lambda\succeq0\)
for every choice of \(k,I,J,\lambda\). Their exact Sage checks covered
every irreducible immanant of every square submatrix of the leading truncations
\(H_n\) for \(n\le6\) \cite[Theorem~4.2 and Conjecture~5.1]{LiHankel}.

Our first theorem determines both endpoints of the support for every
shape. Set \(D=\sum_{a=1}^k(i_a+j_a)\),
\(n(\lambda)=\sum_{r\ge1}(r-1)\lambda_r\), and
\(m=\max(i_k,j_k)\). Pad partitions with zeros and use
\(\binom{n}{h}=0\) for \(h>n\). For independent
variables \(z_0,\ldots,z_m\), define
\[
 G_0(\mathbf z)=
 \Imm_\lambda\left(
 \left(\sum_{h=0}^m z_h\binom{i_a}{h}\binom{j_b}{h}\right)_{a,b=1}^k
 \right).
\]

\begin{theorem}\label{thm:endpoints}
The least and greatest exponents of \(F_\lambda\) are
\(n(\lambda)\) and \(D-n(\lambda)\). Their common coefficient is
\begin{equation}\label{eq:coefficient}
 2^{k-\lambda_1}
 \left[\prod_{h=0}^m z_h^{\lambda_{h+1}}\right]G_0(\mathbf z)
 \ \ge\ 2^{k-\lambda_1}\prod_{r\ge1}\lambda_r!.
\end{equation}
\end{theorem}

In the determinant case \(\lambda=(1^k)\), this gives the endpoint
exponents \(\binom{k}{2}\) and \(D-\binom{k}{2}\).
The coefficient in \eqref{eq:coefficient} then equals
\[
 2^{k-1}\det\!\left[\binom{i_a}{h}\right]_{\substack{1\le a\le k\\0\le h<k}}
          \det\!\left[\binom{j_b}{h}\right]_{\substack{1\le b\le k\\0\le h<k}},
\]
by Cauchy--Binet. These exponents and the determinant coefficient
are the \(\theta=0\) specialization of Zeng's extreme-coefficient
theorem for arbitrary ordered Hankel minors, with first Jacobi
weight \(2\) and all later weights \(1\)
\cite[Theorem~4.1]{Zeng}.

For a square matrix \(N\), let \(N^{\hat p}\) denote deletion of its
row and column at position \(p\). Use \(\det(\varnothing)=1\).

\begin{theorem}\label{thm:positivity}
For every \(k\ge1\) and every \(I,J\) as above,
\(F_{(k)}\succeq0\) and \(F_{(1^k)}\succeq0\).
If \(k\le4\), then \(F_\lambda\succeq0\) for every \(\lambda\vdash k\).
For all \(k\ge2\), we have
\begin{align}
 M_{pp}\det M^{\hat p} &\succeq \det M\quad (1\le p\le k),
       \label{eq:deletion}\\
 F_{(2,1^{k-2})}(q) &\succeq (k-1)\det M. \label{eq:hook}
\end{align}
\end{theorem}

Here the determinant case is the known Hankel minor theorem, and the
permanent case follows from entrywise positivity. Beyond order four,
the full coefficientwise conclusions of Theorem~\ref{thm:positivity}
are for \((k)\), \((1^k)\), and \((2,1^{k-2})\).
The generic polynomial \(M_{pp}\det M^{\hat p}-\det M\) is the
immanant of the per-vertex function which equals
\(-\operatorname{sgn}(\sigma)\) when \(\sigma(p)\ne p\) and vanishes
otherwise. It is the cycle-length-two threshold case of the marked
cycle sums used by Dong, Wu and Gao for real nonnegativity
\cite[Section~2]{DongWuGao} and of the per-vertex Kazhdan--Lusztig
positivity theorem of McNulty \cite[Theorem~1.3]{McNulty}.
Equation~\eqref{eq:deletion} asserts coefficientwise nonnegativity
after evaluation on \(M\). Its sum over \(p\) yields the polynomial
counterpart \eqref{eq:hook} of the last comparison in Skandera's
real hook chain.

Section~\ref{sec:closure} shows that the aligned deletion inequalities
for all submatrices are preserved under products and uses a tridiagonal
production matrix to prove \eqref{eq:deletion}.
Section~\ref{sec:endpoints} derives the endpoint formula from a
moment factorization, Young's rule and a Pascal path construction.
Section~\ref{sec:hook} proves \eqref{eq:hook} and completes the
order-four result using positive products of ordered minors.

\section{The aligned deletion inequality}\label{sec:closure}

\subsection{Closure under products}

\begin{lemma}\label{lem:product}
Let \(A\) and \(B\) be finite matrices over \(\mathbb Z[q]\) with
compatible dimensions. Suppose that both have coefficientwise
nonnegative ordered minors and that each of their ordered square
submatrices \(N\) satisfies
\(N_{pp}\det N^{\hat p}\succeq\det N\) at every position \(p\).
Then \(AB\) has both properties.
\end{lemma}

\begin{proof}
Cauchy--Binet gives minor nonnegativity. Fix \(N=(AB)[I,J]\)
of order \(k\), and fix a position \(p\). For a list \(K\), let
\(K^{\hat p}\) denote the list with its entry at position \(p\) removed.
For each increasing intermediate list \(K=(k_1,\ldots,k_k)\)
in Cauchy--Binet, the hypotheses and nonnegativity give
\begin{align*}
 \det A[I,K]\det B[K,J]
 &\preceq A_{i_p,k_p} B_{k_p,j_p}
     \det A[I^{\hat p},K^{\hat p}]
     \det B[K^{\hat p},J^{\hat p}].
\end{align*}
The map \(K\mapsto(k_p,K^{\hat p})\) is injective because \(K\)
can be reconstructed by sorting the union. Extend the sum of
the upper bounds to all pairs \((s,L)\) of an intermediate index
and an increasing intermediate list of length \(k-1\), allowing
\(s\in L\). Every additional term is coefficientwise nonnegative.
The sum over \(s\) is \((AB)_{i_p,j_p}\), and Cauchy--Binet makes the
sum over \(L\) equal to \(\det(AB)[I^{\hat p},J^{\hat p}]\).
This proves the deletion inequality.
\end{proof}

Both properties are inherited by ordered submatrices and are
preserved by transposition. They also hold for diagonal matrices
with coefficientwise nonnegative entries. If a square matrix has
both properties, adjoining a leading \(1\) as a separate diagonal
block preserves them. A minor using just one added index is zero,
and one using both reduces by expansion along the leading \(1\).
For a deletion at the leading position the latter case gives equality.

\subsection{The moment factors}

For \(n,h\ge0\), define
\[
 L_n(x)=(1+x)^n(1+q/x)^n,\qquad
 b_{n,h}=[x^h]L_n(x)=\sum_{u\ge0}\binom{n}{u}\binom{n}{u+h}q^u.
\]
Thus \(b_{n,h}=0\) for \(h>n\), and
\([x^{-h}]L_n(x)=q^h b_{n,h}\) for \(h>0\). Taking the constant
term of \(L_iL_j=L_{i+j}\) yields
\begin{equation}\label{eq:moments}
 W_{i+j}(q)=\sum_{h\ge0}c_h q^h b_{i,h}b_{j,h},
 \qquad c_0=1,\quad c_h=2\quad(h\ge1).
\end{equation}
Multiplying by \(L_1(x)=1+q+x+q/x\) gives
\((b_{n+1,h})_{h\ge0}=(b_{n,h})_{h\ge0}P\), with
\begin{equation}\label{eq:production}
 P_{t,t}=1+q,\quad P_{t,t+1}=1,\quad P_{1,0}=2q,\quad
 P_{t+1,t}=q\quad(t\ge1)
\end{equation}
and all other entries vanish. The exceptional entry follows because
the coefficients at heights \(1\) and \(-1\) both contribute
\(q b_{n,1}\) to the next constant term.
This is the tridiagonal production matrix in Wang and Zhu's
determinant proof \cite[Corollary~3.4(vi)]{WangZhu}.

\begin{lemma}\label{lem:tridiagonal}
The ordered minors of \(P\) are coefficientwise nonnegative,
and every ordered square submatrix of \(P\) satisfies the aligned
deletion inequality at every position.
\end{lemma}

\begin{proof}
Fix a square submatrix \(N\) with row and column lists \(R,C\).
In a supported permutation term, suppose rows \(r<s\) are
assigned columns \(v>u\), respectively. Tridiagonal support gives
\(s-1\le u<v\le r+1\). Hence \(s=r+1\) and \((v,u)=(r+1,r)\).
The rows occupy adjacent positions, as do the assigned columns.
Such inversions cannot overlap. An overlap would give another
inversion between nonadjacent rows by transitivity. Swapping
each inverted pair removes it without altering the comparisons
with other assigned columns, because its columns differ by one.
The resulting increasing permutation is the identity and is
supported, since each corrected pair uses two diagonal entries.

If the identity is supported, every supported permutation is
therefore a product of disjoint adjacent swaps. An adjacent pair
can be swapped exactly when the two positions have identical
row and column lists \((t,t+1)\). Indeed, an inversion forces
these rows and columns, and sorting all inversions places the
columns of the pair at those row positions. Conversely, each
collection of disjoint swaps of this kind gives a supported term.
If there are no supported terms, the minor vanishes. Otherwise,
the determinant expansion factors into singleton entries and
determinants of consecutive principal blocks on the runs of
swappable pairs.

For a consecutive principal block of length \(d\), its determinant
is \(1+q+\cdots+q^d\) when the starting index is positive and
\(1+q^d\) when the starting index is zero, for \(d\ge1\).
In the first case the initial values are \(d_0=1\), \(d_1=1+q\).
The recurrence \(d_j=(1+q)d_{j-1}-qd_{j-2}\) follows from
expansion along the last row. In the second case
\(d_1=1+q\) and \(d_2=(1+q)^2-2q=1+q^2\), with the same
recurrence for \(j\ge3\). Induction gives both formulas and proves
minor nonnegativity.

In \(N_{pp}\det N^{\hat p}-\det N\), the terms fixing \(p\)
cancel. Each remaining supported term swaps \(p\) with an
adjacent position. For each possible pair \((a,a+1)\) containing
\(p\), the negative sign of the swap cancels the subtraction.
The sum for that pair is \(N_{a,a+1}N_{a+1,a}\) times the
minor obtained by deleting both positions from each list.
Indeed, every supported term of that smaller minor extends by
the chosen swap, with its sign multiplied by \(-1\).
The resulting products are coefficientwise nonnegative.
\end{proof}

\subsection{Transfer to the Hankel matrix}

Set \(B_m=(b_{n,h})_{0\le n,h\le m}\). The row recurrence gives
\begin{equation}\label{eq:factorization}
 B_m=(1\oplus B_{m-1})X_m,\qquad
 H[\{0,\ldots,m\},\{0,\ldots,m\}]
 = B_m\operatorname{diag}(c_h q^h)_{h=0}^m B_m^{\mathsf T},
\end{equation}
with the first identity for \(m\ge1\) and the second for \(m\ge0\).
The first row of \(X_m\) is \((1,0,\ldots,0)\), and its remaining
rows are rows \(0,\ldots,m-1\) of \(P\) restricted to columns
\(0,\ldots,m\). A minor using the first row without column \(0\)
has a zero row. Its deletion difference is also zero since any
deletion of that row has a zero multiplier.
When column \(0\) is present, expansion along the first row reduces
the minor and every deletion at a later position to a minor and
deletion in \(P\). Deletion at the first position gives equality.
The minors omitting the first row are already minors of \(P\).
By Lemmas~\ref{lem:product} and \ref{lem:tridiagonal} and
induction from \(B_0=(1)\), all \(B_m\) have both properties.
The second identity, which is \eqref{eq:moments} in matrix form,
proves both properties for every truncation of \(H\).
Every ordered square submatrix of \(H\) lies in one of these
truncations. This proves \eqref{eq:deletion}.

\section{Extremal coefficients}\label{sec:endpoints}

\subsection{The first possible degree}

Let \(G(q,\mathbf z)\) be the \(\lambda\)-immanant of the matrix
with entries \(\sum_{h=0}^m z_h b_{i_a,h}b_{j_b,h}\).
Its specialization at \(q=0\) is \(G_0(\mathbf z)\), and
\eqref{eq:moments} gives \(F_\lambda\) by substituting
\(z_h=c_hq^h\). Fix a height list \((h_1,\ldots,h_k)\) in the
expansion, with \(u_h\) positions of height \(h\).
Let \(K\le S_k\) be the subgroup permuting positions within each
height class. The product multiplying \(\chi^\lambda(\sigma)\)
is invariant under right multiplication of \(\sigma\) by \(K\),
so it is constant on each left coset \(\sigma K\).
In a representation affording \(\chi^\lambda\), averaging over \(K\)
projects onto the \(K\)-fixed space. The character sum on
\(\sigma K\) is therefore \(|K|\) times the trace of the action
of \(\sigma\) composed with that projection. In particular,
the height list contributes zero if the fixed space vanishes.

The fixed-space dimension is the multiplicity of
\(\chi^\lambda\) in the permutation representation on \(S_k/K\).
An equivariant map from that representation to the irreducible
module is determined by the \(K\)-fixed vector assigned to the
identity coset, and every such vector determines a map.
The subgroup is conjugate to a Young subgroup for the partition
obtained by sorting the nonzero \(u_h\). Young's rule
\cite[Section~2.11]{SymmetricGroup} counts the multiplicity by semistandard
tableaux of shape \(\lambda\) and that sorted content.
For every \(r\ge1\), the entries of a semistandard tableau
with labels at most \(r\) must lie in the first \(r\) rows,
by strict increase down columns. Thus, for a nonzero
contribution, the sum of the \(r\) largest multiplicities is at
most \(\sum_{j\le r}\lambda_j\). In particular,
\(\sum_{h<r}u_h\le\sum_{j\le r}\lambda_j\). It follows that
\begin{equation}\label{eq:tails}
 \sum_{h\ge0}h u_h
 =\sum_{r\ge1}\left(k-\sum_{h<r}u_h\right)
 \ge\sum_{r\ge1}\left(k-\sum_{j\le r}\lambda_j\right)
 = n(\lambda).
\end{equation}
Equality forces equality for every \(r\), hence
\(u_h=\lambda_{h+1}\) for each \(h\).
Under \(z_h=c_hq^h\), the left side of \eqref{eq:tails} is
the degree supplied by the \(z\)-monomial. Each \(b_{n,h}\) is
a polynomial. Thus all degrees below \(n(\lambda)\) vanish,
and only constant terms from the \(b_{n,h}\) contribute to
degree \(n(\lambda)\). This yields the expression in
\eqref{eq:coefficient}, since the positive heights contribute
the factor \(2^{k-\lambda_1}\).

\subsection{A path contribution at that degree}

Use a finite directed graph with vertices \((t,h)\) at
integer times \(-i_k,\ldots,0\) and heights \(0,\ldots,m\).
Its steps are \((1,0)\) and \((1,1)\), and its sources are
\((-i_a,0)\). The paths to \((0,h)\) are counted by
\(\binom{i_a}{h}\). Take a disjoint copy with the times
\(-j_k,\ldots,0\), reverse its edges, and use the vertices
\((-j_b,0)\) of this copy as sinks. Join corresponding
time-zero vertices by arcs directed from the first copy to the
second, weighted \(z_h\). The graph is acyclic and its path
matrix is the matrix defining \(G_0\) when every other edge
has weight \(1\).

Give those other edges independent weights for the moment.
The indexed source and sink lists are compatible in the sense
of \cite[Corollary~3.5]{LiCatalan}. To see this, consider paths
from source \(a\) to sink \(d\) and from source \(b\) to sink \(c\),
with \(a<b\) and \(c<d\). In an ordinary Pascal half a path
starting earlier is weakly higher at the start of a later path.
If its final height is strictly lower, the paths meet because
their height difference changes by at most one per time step.
If the central height of the first path exceeds that of the
second, this reasoning applies in the source half, where source
\(b\) starts earlier. If the central height of the first path
is lower, apply it in the sink half with edges reversed back,
where sink \(d\) starts earlier. Equal central heights give a
common joining arc. The cited path-immanant theorem therefore
gives nonnegative coefficients in all the independent edge
weights.

Choose heights \(h_a\) in increasing order with multiplicities
\(\lambda_{h+1}\). Then \(h_a\le a-1\le\min(i_a,j_a)\).
In each ordinary Pascal half, take the path from the vertex
indexed by \(a\) that rises at every step until height \(h_a\)
and then stays at that height. If two paths have distinct
targets, the one with the larger target starts earlier and is
strictly higher at every common time. Its elapsed time and
its target height are both strictly larger, so the minimum of
the two is also strictly larger. For equal targets the paths
can meet only at the target height and then share the same
horizontal segment. Thus the chosen edge multiset has a unique
route in the first half from each source to its central height,
and a unique route along the reversed path in the second half
from that height to each sink assigned to it. The full families
using this multiset are in bijection with the permutations
preserving all height classes.

Consequently the coefficient of the chosen edge monomial is
the sum of \(\chi^\lambda\) over that subgroup. It equals
\(\prod_r\lambda_r!\) times the dimension of the fixed space.
Young's rule gives dimension one because there is precisely
one semistandard tableau of shape and content \(\lambda\).
The \(\lambda_1\) entries equal to one fill the first row, and
the same reasoning applies successively to the remaining rows
and labels. Since all other coefficients of the independently
weighted path immanant are nonnegative, setting the nonjoining
weights to \(1\) proves the lower bound in \eqref{eq:coefficient}.
In particular, the degree \(n(\lambda)\) occurs. Finally,
\(q^n W_n(1/q)=W_n(q)\), and every product in
\eqref{eq:immanant} has the same reversal exponent \(D\).
It follows that \(q^D F_\lambda(1/q)=F_\lambda(q)\), proving
Theorem~\ref{thm:endpoints}.

\section{The hook and the remaining order-four cases}\label{sec:hook}

The character of the permutation representation on \(k\) points
is \(\#\operatorname{Fix}(\sigma)\). Young's rule decomposes
it into the trivial representation and the irreducible of shape
\((k-1,1)\): the \(k-1\) entries equal to one must fit in the first
row, and each of the two possible shapes gives a unique tableau.
Since conjugation of partitions corresponds to tensoring with
the sign character \cite{SymmetricGroup}, we have
\[
 \chi^{(2,1^{k-2})}(\sigma)
 =\operatorname{sgn}(\sigma)\bigl(\#\operatorname{Fix}(\sigma)-1\bigr).
\]
The signed sum of permutation terms fixing \(p\) is
\(M_{pp}\det M^{\hat p}\), because the sign of a permutation
fixing \(p\) is the sign of its restriction. Hence
\begin{equation}\label{eq:hookidentity}
 F_{(2,1^{k-2})}-(k-1)\det M
 = \sum_{p=1}^k\bigl(M_{pp}\det M^{\hat p}-\det M\bigr).
\end{equation}
Each summand is coefficientwise nonnegative by
\eqref{eq:deletion}, proving \eqref{eq:hook}. This establishes
full coefficientwise nonnegativity for all shapes through order
three and leaves \((3,1)\) and \((2,2)\) at order four.

\begin{lemma}\label{lem:order4}
For a generic matrix of order four, the immanants of shapes
\((3,1)\) and \((2,2)\) are the positive sums of products of
ordered minors specified in Table~\ref{tab:products}.
\end{lemma}

\begin{table}[!ht]
\centering
\caption{Terms \((w,B,v)\) specifying products of ordered minors.}
\label{tab:products}
\begin{tabular}{@{}c@{\qquad}c@{}}
\hline
Shape \((3,1)\) & Shape \((2,2)\)\\
\hline
\((2,01,0132)\)    & \((2,12/03,0123)\)\\
\((2,02,0321)\)    & \((2,12/03,1032)\)\\
\((1,03,0123)\)    & \((1,02/13,0213)\)\\
\((1,03,0213)\)    & \((1,02/13,2031)\)\\
\((2,12,3120)\)    & \((1,01/23,0213)\)\\
\((1,12/03,1032)\) & \((1,01/23,1302)\)\\
\((1,13,0123)\)    & \\
\((1,13,2103)\)    & \\
\((1,02/13,1032)\) & \\
\((1,23,0123)\)    & \\
\((1,23,1023)\)    & \\
\((1,01/23,2301)\) & \\
\hline
\end{tabular}
\end{table}

\begin{proof}
Label positions \(0,1,2,3\). In a term \((w,B,v)\),
\(B\) lists the nonsingleton row blocks, with a slash
separating blocks. Every position omitted from \(B\) is its
own block. Take the ordered minor with row list \(U\) and
column set \(v(U)\) for each block \(U\), and multiply their
product by \(w\). The column sets are ordered increasingly,
and each displayed one-line permutation \(v\) increases on
each of its row blocks.

Let \(K_B\) be the subgroup preserving the blocks. Determinant
expansion gives the coefficient of the permutation monomial
for \(\sigma\) in a table column as
\begin{equation}\label{eq:certificate}
 \sum_{\substack{(w,B,v)\ \text{in that column}\\ v^{-1}\sigma\in K_B}}
     w\,\operatorname{sgn}(v^{-1}\sigma).
\end{equation}
One can compute these sums by starting with \(w\) at \(v\)
for each row of the table, subtracting \(w\) at \(v\tau\) for
each within-block transposition \(\tau\), and adding \(w\) at
\(v\tau_1\tau_2\) if the row contains two paired blocks.
For the cycle types \((1^4)\), \((2,1^2)\), \((2,2)\), \((3,1)\),
and \((4)\), this gives the lists \((3,1,-1,0,-1)\) and
\((2,0,2,-1,0)\) in the respective table columns.
These are the corresponding irreducible character values
by the Murnaghan--Nakayama rule \cite[Theorem~4.10.2]{SymmetricGroup}.
Both sides are linear combinations of the permutation
monomials, proving the identities.
\end{proof}

When the matrix is \(H[I,J]\), all factors in the table
are coefficientwise nonnegative by the Hankel minor theorem.
This finishes the proof of Theorem~\ref{thm:positivity}.

\section*{Methods}
The arguments are given in
Sections~\ref{sec:closure}--\ref{sec:hook}. The supplementary Python
script expands each product of minors by enumerating its within-block
swaps. It compares the integer coefficient of each of the 24
permutation monomials with the corresponding character value
computed from cycle lengths.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the exact symbolic verification script \texttt{check\_order\_four.py} and usage instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}